\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[margin=1.02in]{geometry}
\usepackage{needspace}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbf Z}\newcommand{\Q}{\mathbf Q}\newcommand{\F}{\mathbf F}
\newcommand{\et}{\mathrm{\acute et}}\newcommand{\mot}{\mathrm M}
\newcommand{\cO}{\mathcal O}\newcommand{\m}{\mathfrak m}
\newcommand{\pp}{\mathfrak p}\newcommand{\LL}{\mathcal L}
\newcommand{\gclass}[1]{[#1]_G}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Pic}{Pic}\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\divi}{div}\DeclareMathOperator{\cl}{cl}
\newcommand{\Fil}{\operatorname{Fil}_{\mot}}
\newcommand{\gr}{\operatorname{gr}_{\mot}}
\title[Failure of symbol generation]{Failure of symbol generation in $p$-adic vanishing cycles}
\date{September 27, 2026}
\thanks{The text was generated and revised by ChatGPT. Claude reviewed an earlier version.}
\hypersetup{pdftitle={Failure of symbol generation in p-adic vanishing cycles},pdfauthor={},pdfsubject={Failure of degree-two symbol generation detected by torsion in K1}}
\begin{document}
\begin{abstract}
For every odd prime $p$, we construct a regular strictly henselian
local ring $A$ whose generic fibre has \'etale cohomology classes in
$H^2_{\et}(A[1/p],\mu_p^{\otimes2})$ which are not sums of cup products
of degree-one classes. The ring is the strict henselization of a local
ring on a finite-type arithmetic scheme. A unit on a principal divisor gives
an element of order $p$ in $SK_1(A[1/p])$, detected by its
localization boundary on the special fibre. Adams--Riemann--Roch and the
connectivity of the motivic filtration show that this element has nonzero
image in $H^3_{\mot}(A[1/p],\Z(2))$. The integral coefficient sequence
then gives the cohomological obstruction. Only the eigenvalues $4$ and
$8$ of $\psi^2$ are needed.
\end{abstract}
\maketitle

\section{Introduction}

The local groups of $p$-adic vanishing-cycle theory include
$H^q_{\et}(A[1/p],\mu_{p^n}^{\otimes q})$, where $A$ is a strictly
henselian local ring of mixed characteristic $(0,p)$. They are the closed
geometric stalks of the higher direct images for
$j:\Spec A[1/p]\hookrightarrow\Spec A$ \cite[\S1.1]{BK}.
A unit on the generic fibre defines a Kummer class in degree one;
products of these classes are called \emph{symbols}.

Bloch--Kato described these groups for smooth models using symbols and
differential forms \cite{BK}. Fontaine--Messing and Kato developed the
crystalline and syntomic approach \cite{FM,Kato}. Hyodo treated
semistable reduction \cite{Hyodo}, and Saito--Sato proved symbol
generation for quasi-log-smooth pairs under their stated hypotheses
\cite[Theorem~1.1]{SS}. L\"uders--Morrow obtained a comparison with
Milnor $K$-theory for local, $p$-henselian, ind-smooth algebras over a
complete mixed-characteristic discrete valuation ring, with infinite
residue field \cite[Theorem~1.3(i)]{LM}.

We show that regularity of the total local ring alone does not imply
symbol generation. The field norm-residue theorem \cite{Voevodsky}
allows entries which need not be units on the generic fibre.
Bhatt--Mathew's syntomic image theorem further distinguishes symbols
of total-space units from those of generic-fibre units
\cite[Theorem~1.8 and footnote~2]{BM}. Our example fails generation
even by the latter, at a geometric stalk on a finite-type arithmetic
scheme.

Fix an odd prime $p$ and put $k=\overline{\F}_p$. Set
\begin{equation}\label{eq:ring}
 A_0=\bigl(\Z[x,y,z]/(p-x^p-yz)\bigr)_{(p,x,y,z)},\qquad
 A=A_0^{\mathrm{sh}},\qquad U=\Spec A[1/p].
\end{equation}
The strict henselization is taken with residue field $k$. Put
$S=A/pA$, $\pp=(x,y)\subset S$, and let $P=V(\pp)$ be its prime Weil
divisor. Write $i:D=V(y)\hookrightarrow U$.
We use $K$ for the $K$-theory of perfect complexes and $G$ for the
$G$-theory of coherent sheaves, with their homotopy groups written
additively. A unit class is denoted by $[u]\in K_1$, and a coherent-module
class by $\gclass M\in G_0$. Set
\[
 SK_1(X)=\ker\bigl(\det:K_1(X)\to\Gamma(X,\cO_X^\times)\bigr).
\]
The map $\partial_p:K_1(U)\to G_0(S)$ is the Cartan map followed by
the connecting homomorphism of the canonical localization sequence
\begin{equation}\label{eq:localization}
 G(S)\longrightarrow G(A)\longrightarrow G(U)\longrightarrow\Sigma G(S)
\end{equation}
\cite[V, Theorem~5.1 and Application~6.1]{Weibel}.

\begin{theorem}\label{thm:main}
The ring $A$ is regular strictly henselian of dimension three.
The class $\tau=i_*[x]\in SK_1(U)$ has exact order $p$ and satisfies
\[
 \partial_p\tau=\gclass{S/\pp}\ne0.
\]
Its image under the integral motivic edge map
\[
 \epsilon_U:SK_1(U)\longrightarrow H^3_{\mot}(U,\Z(2))
\]
of Lemma~\ref{lem:edge} has exact order $p$. Consequently the cup-product map
\begin{equation}\label{eq:cup}
 H^1_{\et}(U,\mu_p)\otimes_{\F_p}H^1_{\et}(U,\mu_p)
 \longrightarrow H^2_{\et}(U,\mu_p^{\otimes2})
\end{equation}
is not surjective.
\end{theorem}

For $X=\Spec\bigl(\Z[x,y,z]/(p-x^p-yz)\bigr)$ and
$j:X[1/p]\hookrightarrow X$, this gives failure of symbol generation
at the geometric point over $(p,x,y,z)$, by the description of the
stalks of $R^qj_*\mu_p^{\otimes q}$ in \cite[Tag~03Q9]{Stacks}.

The $K$-theory class is the pushforward of the unit $x$ on $D$, where
$x^p=p$. Its special-fibre boundary is detected by a nontrivial line
bundle. The remaining step is to detect its motivic weight. After
inverting $2$, Adams--Riemann--Roch gives $\psi^2\tau=4\tau$, whereas
$\psi^2$ acts by $8$ on the kernel of the weight-two edge. These
eigenvalues differ by a unit in $\Z[1/2]$. Since $p$ is odd,
this proves nonvanishing of the integral motivic image. The argument
uses motives only on the regular characteristic-zero scheme $U$.

\section{The torsion class and its localization boundary}

\begin{lemma}\label{lem:geometry}
The ring $A$ is regular strictly henselian of dimension three,
$p$ is prime in $A$, and $U$ is a regular noetherian $\Q$-scheme of
dimension two with $\Pic(U)=0$. The ring $S$ is a normal domain,
regular away from its closed point, and
\begin{equation}\label{eq:divisor}
 \divi_S(y)=pP,\qquad \cl(P)\ne0\quad\text{in }\Cl(S).
\end{equation}
\end{lemma}
\begin{proof}
The equation of $A_0$ has nonzero linear term $p$ in the regular local
ring $\Z[x,y,z]_{(p,x,y,z)}$. Hence $A_0$ is regular of dimension three
with parameters $x,y,z$. Strict henselization preserves these properties,
so $A$ is a noetherian regular strictly henselian local ring with the
same parameters \cite[Tags~06LK and~06LN]{Stacks}.

Put $S_0=A_0/pA_0=(\F_p[x,y,z]/(x^p+yz))_{(x,y,z)}$.
The $y$-adic valuation shows that $-yz$ is not a $p$-th power in
$\F_p(y,z)$, so $X^p+yz$ is irreducible over that field and $S_0$
is a domain. This two-dimensional hypersurface is Cohen--Macaulay;
its partial derivatives in $y,z$ are $z,y$, and a prime containing
both also contains $x$. Thus $S_0$ is regular off its closed point,
and Serre's criterion gives normality. Since
$S\simeq S_0^{\mathrm{sh}}$ \cite[Tag~05WS]{Stacks}, it too is a
two-dimensional normal local domain \cite[Tags~06DI and~06LK]{Stacks}.
In particular, $S$ is regular away from its closed point, and $p$ is
a nonzero prime element of $A$.

Factoriality of regular local rings and their localizations gives
\begin{equation}\label{eq:units}
 A[1/p]^\times=A^\times p^{\Z},\qquad\Pic(U)=0
\end{equation}
\cite[Tags~0AG0 and~0BCH]{Stacks}.
The closed point of $\Spec A$ is removed in $U$, while the height-two
prime $(y,z)$ survives: $A/(y,z)$ is a discrete valuation ring with
uniformizer $x$, and $p=x^p\ne0$ in this quotient. Therefore $\dim U=2$.

Since $A/(x,y)$ is a discrete valuation ring with uniformizer $z$,
$\pp=(x,y)$ is a height-one prime of $S$. It is the unique prime
minimal over $y$, since $x^p=-yz$. At $\pp$, the element $z$ is a
unit and $y=-x^p/z$, so $x$ is a uniformizer. This proves
$\divi_S(y)=pP$. Since $p=x^p+yz\in\m_A^2$, the images of $x,y$
in $\m_S/\m_S^2$ are independent. They are therefore independent in
$\pp/\m_S\pp$, so $\pp$ is not principal.
A height-one prime of trivial divisor class in a normal
domain is principal. Hence $\cl(P)\ne0$, and it has exact order $p$.
\end{proof}

Let $Y=\Spec S\setminus\{\m_S\}$ and $\LL=\cO_Y(P\cap Y)$.
Normality and regularity off the closed point give
$\Pic(Y)=\Cl(S)$; thus $[\LL]$ has order $p$ and
$\pp|_Y=\LL^{-1}$. We write Picard groups additively.

\begin{proposition}\label{prop:K}
The pushforward $\tau=i_*[x]$ belongs to $SK_1(U)$, is killed by $p$,
and satisfies $\partial_p\tau=\gclass{S/\pp}$. This boundary is nonzero;
in particular, $\tau$ has exact order $p$.
\end{proposition}
\begin{proof}
Since $y$ is part of a regular system of parameters of $A$, the ring
$B=A/yA$ is regular. Hence $D=\Spec B[1/p]$ is regular, and $x^p=p$
makes $x$ a unit on $D$.
Restriction of scalars along the regular closed immersion $i$ preserves
perfect complexes and defines $i_*:K_1(D)\to K_1(U)$.
The class $\tau$ vanishes at the generic point of $U$, so its determinant
is one. The projection formula gives
\begin{equation}\label{eq:annihilation}
 p\tau=i_*[x^p]=[p]\cdot[i_*\cO_D]=0,
\end{equation}
since $0\to\cO_U\xrightarrow{y}\cO_U\to i_*\cO_D\to0$ is exact
\cite[V, Projection Formula~3.12]{Weibel}.

On $\Spec B$ one has $p=x^p$ and $D=\Spec B[1/x]$.
The boundary of multiplication by $x$ is the class of its cokernel
$B/xB$. Naturality of \eqref{eq:localization} for
$\Spec B\hookrightarrow\Spec A$ and d\'evissage therefore give
\begin{equation}\label{eq:boundary}
 \partial_p\tau=\gclass{A/(x,y)}=\gclass{S/\pp}
\end{equation}
\cite[V, Exercise~5.1]{Weibel}. The multiplicity is one: this is the
boundary of $x$, not of $x^p$.

To detect this class, restrict to $Y$ and take the determinant:
\[
 G_0(S)\longrightarrow G_0(Y)\simeq K_0(Y)
 \xrightarrow{\det}\Pic(Y).
\]
The image of $\gclass{S/\pp}$ is $[\cO_{P\cap Y}]$.
The exact sequence
$0\to\LL^{-1}\to\cO_Y\to\cO_{P\cap Y}\to0$
shows that its determinant is $[\LL]\ne0$.
\end{proof}

Equivalently, $\tau$ is multiplication by $x$ on the perfect complex
$[\cO_U\xrightarrow{y}\cO_U]$, in degrees $-1,0$. This is a
quasi-isomorphism, but not an automorphism of either free term; it
cannot be cancelled as a difference of termwise automorphisms.

\section{Adams operations and motivic detection}

For a regular noetherian $\Q$-scheme $X$, let
$F^rK(X)=\Fil^rK(X)$ be the integral motivic filtration, with
$F^0K(X)=K(X)$ and
\begin{equation}\label{eq:graded}
 \gr^rK(X):=\operatorname{cofib}(F^{r+1}K(X)\to F^rK(X))
 \simeq R\Gamma_{\mot}(X,\Z(r))[2r].
\end{equation}
We use the filtration and regular-scheme comparison in
\cite[Theorem~3.6, Theorem~6.1(2), Remark~6.3]{EM}.
For $\dim X\leq2$, its connectivity bound is
\begin{equation}\label{eq:connectivity}
 \pi_nF^rK(X)=0\qquad(n<r-2).
\end{equation}
This is \cite[Theorem~3.6(1)]{EM} transported along the regular-scheme
comparison (for noetherian schemes, valuative dimension equals Krull
dimension). No finite-type hypothesis is required. The Adams operation
$\psi^2$ preserves this filtration after inverting $2$ and acts by
$2^r$ on $\gr^rK(X)[1/2]$
\cite[Theorem~4.14]{EM}. On regular affine schemes it agrees with the
classical higher Adams operation \cite[Appendix~B.1]{EM}.
Here $[1/2]$ localizes spectra or abelian groups, not the scheme $X$.

\begin{lemma}[The two relevant weights]\label{lem:edge}
For an integral regular noetherian $\Q$-scheme $X$ of dimension at most
two, there is a natural surjection
\[
 \epsilon_X:SK_1(X)\longrightarrow H^3_{\mot}(X,\Z(2))
\]
induced by $F^2K(X)\to\gr^2K(X)$. On
$(\ker\epsilon_X)[1/2]$, the operation $\psi^2$ is multiplication by $8$.
Consequently $\epsilon_X[1/2]$ is injective on the subgroup on which
$\psi^2$ is multiplication by $4$.
\end{lemma}
\begin{proof}
In weight zero, $\pi_n\gr^0K(X)=0$ for $n>0$
\cite[Theorem~3.6(3), Theorem~6.1(2)]{EM}.
In weight one, the low-degree comparison gives
\[
 \pi_2\gr^1K(X)=0,\qquad
 \pi_1\gr^1K(X)=\Gamma(X,\cO_X^\times)
\]
\cite[Corollary~7.11]{EM}.
Thus $\pi_1F^1K(X)\simeq K_1(X)$, and the map from this group to
$\pi_1\gr^1K(X)$ is the determinant, as can be checked on local rings.
The weight-one cofiber sequence therefore identifies
$\pi_1F^2K(X)=SK_1(X)$.

By \eqref{eq:connectivity}, $F^4K(X)$ is $2$-connective. Hence
\[
 \pi_1F^3K(X)\simeq\pi_1\gr^3K(X)=H^5_{\mot}(X,\Z(3)).
\]
Since $F^3K(X)$ is $1$-connective, the weight-two cofiber sequence gives
\begin{equation}\label{eq:edge-sequence}
 H^5_{\mot}(X,\Z(3))\longrightarrow SK_1(X)
 \xrightarrow{\epsilon_X}H^3_{\mot}(X,\Z(2))\longrightarrow0.
\end{equation}
After inverting $2$, $\psi^2$ acts by $2^3=8$ on the leftmost group,
so it acts by $8$ on $\ker\epsilon_X$. A class in this kernel with
eigenvalue $4$ is killed by $8-4=4$, and is therefore zero after
inverting $2$.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:adams}
One has $\psi^2\tau=4\tau$ in $K_1(U)[1/2]$.
\end{lemma}
\begin{proof}
For a regular closed immersion, Adams--Riemann--Roch gives
\[
 \psi^2i_*(\xi)=i_*\bigl(\theta^2(N_i^\vee)\,\psi^2(\xi)\bigr)
 \quad\text{in }K_1(U)[1/2]
\]
\cite[Theorem~4.5 and Remark~4.6(a), p.~432]{Kock}. Here $N_i$ is the normal
line bundle, and the Bott class of a line bundle $L$ is
$\theta^2(L)=1+[L]$. The conormal line of the principal divisor $D$
is trivial, so $\theta^2(N_i^\vee)=2$. Also $\psi^2[x]=[x^2]=2[x]$. Applying the
formula to $\xi=[x]$ gives the result. Apply the theorem with base
scheme $U$ and the trivial group scheme. Both $U$ and $D$ are affine
of finite type over this base and have the resolution property, and
$i$ is a regular closed immersion. The closed-immersion formula requires
no completion of $K$-theory. The operations in this formula agree
with the classical higher Adams operations by
\cite[Remark~2.8(a), p.~424]{Kock}, and hence with the filtered
operations used here by \cite[Appendix~B.1]{EM}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:geometry} and Proposition~\ref{prop:K} establish the
assertions about $A$ and $\tau$. Define
$c=\epsilon_U(\tau)\in H^3_{\mot}(U,\Z(2))$.
The class $\tau$ remains nonzero after inverting $2$, since it has
order $p$ and $p$ is odd. Lemmas~\ref{lem:edge} and~\ref{lem:adams}
therefore give $c\ne0$. Since $p\tau=0$ and $\epsilon_U$ is an
integral homomorphism, $pc=0$. Thus $c$ has exact order $p$.

The coefficient triangle and the multiplicative diagonal
motivic--\'{e}tale comparison yield
\begin{equation}\label{eq:bockstein}
 0\longrightarrow H^2_{\mot}(U,\Z(2))/p
 \longrightarrow H^2_{\et}(U,\mu_p^{\otimes2})
 \xrightarrow{\beta}H^3_{\mot}(U,\Z(2))[p]\longrightarrow0
\end{equation}
\cite[Theorem~4.41(1), Remark~4.42]{EM}.
The map $\beta$ is the connecting homomorphism for multiplication by
$p$ on the integral motivic complex, transported by the comparison.
Since $\Pic(U)=0$, Kummer theory makes every degree-one class the
class of a global unit \cite[Tag~03PK]{Stacks}. It lifts to
$H^1_{\mot}(U,\Z(1))=\Gamma(U,\cO_U^\times)$, so products of
degree-one classes lift integrally and have zero Bockstein.
A preimage of $c\ne0$ under \eqref{eq:bockstein} cannot be a sum of
such products.
\end{proof}

\begin{remark}
The construction and nonvanishing of $\tau$ in Section~2 also hold
for $p=2$. The restriction to odd primes enters only when inverting
$2$ to separate Adams weights. It imposes no further restriction:
in particular, the argument applies to $p=3$. We do not assert an
identification of all of $SK_1(U)$ with motivic cohomology, or of all
finite-coefficient $K_2(U)$ with \'etale cohomology.
\end{remark}

\end{document}